\documentclass[11pt]{article}
\usepackage[letterpaper,top=1.05in,bottom=1.03in,left=1.07in,right=1.07in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Arbitrarily high order of contact in asymptotic tensor restriction},pdfauthor={Kevin Cui},pdfsubject={Tensor conversion rates and flattening spectra}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\D}{\mathsf D}
\newcommand{\E}{\mathsf E}
\newcommand{\T}{\mathsf T}
\newcommand{\A}{\mathcal A}
\newcommand{\U}{\mathcal U}
\newcommand{\one}{\mathbf 1}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\bits}{\log_2}
\newcommand{\ee}{\mathrm e}

\newcommand{\bH}{H_2}
\newcommand{\norm}[1]{\left\|#1\right\|}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Arbitrarily high order of contact\\[3pt]
in asymptotic tensor restriction\par}
\vspace{9pt}
{\normalsize Kevin Cui\par}
\end{center}
\begin{abstract}
Two multipartite tensors can agree on the complete singular value
list of every flattening. Can the rates of a common conversion task
distinguish them? For every integer order starting at two, we construct
fixed pairs whose optimal common-label rates first differ at that
order when the demand on one wire varies. Four parties suffice.
For labelled sums of stars, three binary wires per branch suffice
and two force rigidity. At any fixed branch bound of at least three,
the minimum party count for normalized curves grows logarithmically
in the prescribed order. A cubic construction realizes a binary addition chain at the
optimizer. A matching lower bound follows by eliminating all faces
of a box. For local labels we give a six-party realization in which
the entire equal-demand curve agrees. The results hold for ordinary
rational and two-error modular asymptotic restriction.
\end{abstract}
\noindent{\small\textbf{Key words.} Asymptotic tensor restriction, flattening spectra,
order of contact, polynomial optimization, entanglement conversion\par}
\noindent{\small\textbf{MSC 2020.} 15A69, 14P10, 90C26\par}
\section{Introduction}\label{sec:intro}

After supplying a fixed tensor $V$ at unit rate, how much of a
common index can a tensor $U$ still deliver if a specified pair of
parties also requests a wire at rate $t$? Write $\rho_{U,V}(t)$ for
this optimum, in nats per copy, with $t$ measured in bits.
The tensors and the measured wire are fixed as $t$ varies.
We call a curve normalized if $\rho(0)=\ln2$ and $\rho'(0+)=0$.
Analyticity at zero always means an analytic extension from the right.

In a \emph{labelled sum of stars} each branch is a product of binary
wires $e_1\otimes e_1+e_2\otimes e_2$ joining a root to leaves.
All parties read the branch index, including one additional party
with no private wire. The \emph{branch degree} is the largest
number of binary wires in a branch, with multiplicity.

\begin{theorem}[Arbitrary-order separation]\label{thm:main}
For every integer $r\ge2$ there are zero--one tensors $U_0,U_1$
and a common target $V$ with the following properties.
\begin{enumerate}
\item On each labelled bipartition the two supplies have identical
singular values, including multiplicities and zeros.
\item The normalized rate curves are right analytic and satisfy
\begin{equation}\label{eq:main}
          \rho_{U_1,V}(t)-\rho_{U_0,V}(t)
                    =c_r t^r+O(t^{r+1}),\qquad c_r>0 .
\end{equation}
The same curves are obtained for ordinary rational and two-error
modular asymptotic restriction.
\item One can use four parties. Alternatively, all three tensors
can have branch degree at most three, with $O(\log(r+1))$ parties
and $O(\log(r+1))$ branches. In the latter construction the
supplies are incomparable in both orders.
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharp resource bounds]\label{thm:bounds}
Within labelled sums of stars, degree at most two and equality of
all cut spectra force the supplies to agree up to local coordinate
permutations. Fix $D\ge3$ and consider equal-spectrum supplies and a common
target on the same labelled star, all of branch degree at most $D$,
with a fixed root-to-leaf wire demand. Among such normalized
pairs satisfying \eqref{eq:main}, the minimum number of parties is
$\Theta_D(\log(r+1))$.
More precisely, if there are $d$ leaves besides the measured one,
put $N=(D+1)(D+2)^d$. Two normalized curves agreeing to
$o(t^{N(N-1)})$ coincide on a right neighbourhood of zero.
\end{theorem}

The degree counts independent indices, rather than the logarithm
of the number of branches. Both the supply and target degree bounds
matter. The contact convention in \eqref{eq:main} counts the first
different coefficient. Thus all derivatives of orders strictly
below $r$ agree. In particular the order is measured in the demand
itself, without a nonlinear reparametrization.

\paragraph{Proof outline.}
The common block index turns multiplication of wire dimensions
into addition of integer exponents. A type argument reduces the
rate to minimizing the logarithm of a polynomial quotient on a
box, followed by minimization in the price of the measured wire.
Section~\ref{sec:four} gives a four-party example with a closed
formula for the leading coefficient. It also shows how the
coefficient can carry the minimum of a prescribed form, without
requiring its value in the construction.

To keep the branch degree at three we must avoid explicitly
inserting a high power into the tensor. Section~\ref{sec:cubic}
makes the optimizing variables themselves satisfy a recursion
for successive powers. A duplicate of the last variable lets us
perturb the objective invisibly on every cut. The matching lower
bound in Section~\ref{sec:bound} applies even when auxiliary
minimizers lie on the boundary or form a positive-dimensional set.

\paragraph{Local visibility.}
When the branches are visible only to selected parties, the common
index used in the preceding calculation need not be available.
Section~\ref{sec:local} proves a second form of arbitrary-order
separation. With six parties, all cut spectra and the entire
equal-demand curve agree, but the first difference in the full
two-variable expansion can have degree $r$ for any $r\ge2$. The
calibration in this result is interior. Its sharp bounds measure
exponents of the local branches, a different resource from the
number of parties in Theorem~\ref{thm:bounds}.

\paragraph{Context.}
In the language of entanglement conversion the extra outputs are
a pair state and a diagonal state shared by all parties.
An exact complex product map, after local rescaling, is a successful
branch of a stochastic local operation. The rate here counts tensor
powers and the allowed subexponential direct sums. It does not
measure success probability. Section~\ref{sec:four} gives explicit
integer demands for which the lower-order and higher-order examples
make different conversion decisions.

Strassen's asymptotic spectrum converts asymptotic restriction into
scalar tests. We refer to Wigderson and Zuiddam \cite{WZ} for the
comparison theorem and type methods. Our use of label prices and
the two-error order follows \cite{Euclid,AT}. Tree evaluations and
compatible cuts are developed in \cite{CuiTrees,CuiCuts,ZRL}.
For the targets considered here we give direct proofs of both
directions of comparison. In particular we do not use completeness
of a conjectural list of spectral points.

Two closely related questions have different quantifiers.
Houlberg \cite[Theorem 2.1]{Houlberg} constructs four-party tensors
that agree under every proper grouping and have equal Schmidt
spectra, yet incur a nontrivial asymptotic conversion loss. That
grouping condition is stronger than our cut condition. Here the two
supplies are compared against the \emph{same third tensor} while
a side demand varies. Su \cite{Su} proves third-order identification
of hidden parameters in a wire cost model in which lower derivatives
leave a cycle-space ambiguity.

There is also a direct higher-order precedent. In the proof of Su's
strip theorem \cite[Theorem 5.2]{Strip}, the first unequal power sum
of two lists of background weights determines the first unequal
coefficient of a scaled cost increment $xF(1/x)$. In particular,
place $j+1$ with multiplicity $\binom rj$ in one list for even $j$
and the other for odd $j$, $0\le j\le r$. The signed power sums
vanish through degree $r-1$ and differ by $(-1)^r r!$ in degree $r$,
by finite differences. Thus arbitrary contact in a cost model by
itself already follows from that argument. The issue here is its
simultaneous realization with fixed integer tensors, identical cut
spectra, a common target and a prescribed wire load. In the bounded
star model we also determine the sharp branch threshold and the
asymptotic number of parties.

\section{An exact formula for the response}\label{sec:comparison}

\subsection{Orders and notation}
A tensor product collects factors at each party. For a nonempty
set $I$ of parties put
\[
         \D_I(q)=\sum_{h=1}^q\bigotimes_{i\in I}e_h ,
\]
with trivial factors elsewhere. Write $\D(q)$ for a label read by
all parties. A sum $\bigoplus_I$ places its summands in disjoint
coordinate spaces at every party in $I$, before adjoining trivial
factors outside $I$. In an unrestricted direct sum all parties
participate. In particular $K$ global copies of $U$ mean $\D(K)U$.

Given integral source and demand tensors $A_n,B_n$ on a fixed party
set, we consider the following two comparisons. For ordinary
restriction, for every $\epsilon>0$ and all sufficiently large $n$,
some product of rational linear maps sends at most $2^{\epsilon n}$
global copies of $A_n$ to $B_n$. For two-error modular restriction
\cite{AT}, for each such $\epsilon$ and every positive integer $c$
we require for all sufficiently large $n$ an image $Z_n$ with
\begin{equation}\label{eq:mod}
 B_n=Z_n+G_n+L_n,\qquad
 (G_n)_a\in 2^{cn}\Z,\qquad |(L_n)_a|\le 2^{-cn}.
\end{equation}
The same copy bound holds. All maps have dyadic entries of magnitude
and denominator bounded by $2^{bn}$ for some $b$ independent of
$n$, allowed to depend on the tensors, $\epsilon$ and $c$.
A sum of $K$ product maps on one input is equivalent to one product
map on $K$ global copies. For fixed $A,B$ the comparisons use
$A_n=A^{\otimes n},B_n=B^{\otimes n}$.

Use parties $R,Z,0,1,\ldots,d$. Write
$\E_i(q)=\D_{\{R,i\}}(q)$. A nonzero polynomial with nonnegative
integer coefficients defines a sum of stars
\begin{equation}\label{eq:star}
 P(X)=\sum_{a\in\A} X^{m(a)},\qquad
           \T(P)=\bigoplus_{a\in\A}\prod_{i=0}^d \E_i(2^{m_i(a)}).
\end{equation}
The alphabet $\A$ has separate names for repeated monomials.
The party $Z$ reads the global choice and no wire.
The arrays in \eqref{eq:star} have entries zero and one.
Their branch degree is $\deg P$.

Take $U=\T(P)$ and $V=\T(Q)$ on the same parties. For fixed
$\rho,t\ge0$ compare
\begin{equation}\label{eq:task}
        A_n=U^{\otimes n},\qquad
        B_n=V^{\otimes n}\D(\lfloor\ee^{n\rho}\rfloor)
                       \E_0(\lfloor 2^{nt}\rfloor).
\end{equation}
Write $\rho_{P,Q}(t)$ for the supremum of feasible $\rho$, with
value $-\infty$ for an empty slice. Set $\lambda=\ln 2$. We reserve
$X$ for the control variable and use $Y=(Y_1,\ldots,Y_d)$ for
the other variables.

\begin{proposition}[Box formula]\label{prop:box}
For either comparison, \eqref{eq:task} is feasible exactly when
\begin{equation}\label{eq:box}
  \rho+t\ln X\le \ln P(X,Y)-\ln Q(X,Y)
               \qquad ((X,Y)\in[1,2]^{d+1}).
\end{equation}
When feasible, polynomially many copies and integer coordinate
maps suffice. In particular, with
\[
     b(X)=\min_{Y\in[1,2]^d}\frac{P(X,Y)}{Q(X,Y)},\qquad
     A(x)=\ln b(\ee^x),
\]
the rate, wherever the minimum below is nonnegative, equals
\begin{equation}\label{eq:response}
              \rho_{P,Q}(t)=\min_{0\le x\le\lambda}
                              \big(A(x)-tx\big).
\end{equation}
\end{proposition}

\subsection{Constructing the maps}
Let $p$ be a distribution on supply letters, $a(p)$ its mean
exponent vector and $H(p)=-\sum_i p_i\ln p_i$ its entropy.
A type at length $n$ has all $np_i$ integral. The words of that type
give the tensor
\[
        \D(M_n(p))\prod_i \E_i(2^{n a_i(p)}),\qquad
        M_n(p)=\binom{n}{(np_i)_i}.
\]
Every reader can sort wires according to the word. The word itself
is retained as a common label. There are polynomially many types
for each fixed tensor.

Fix a target type $q$ with mean exponent vector $a'(q)$ and
put $v=a'(q)+t e_0$. Minimize
$\ln P(\ee^u)-u\cdot v$ over $u\in[0,\lambda]^{d+1}$, with
coordinatewise exponentiation. At a minimizer $u_*$ put
$p_a=\exp(u_*\cdot m(a))/P(\ee^{u_*})$.
The gradient is $a(p)-v$. By the first-order inequality at a
minimum, $u_*$ minimizes the linear form with that gradient over
the box. Consequently, using \eqref{eq:box},
\begin{align}
 H(p)-\lambda\sum_i(v_i-a_i(p))_+
    &=\ln P(\ee^{u_*})-u_*\cdot v \notag\\
    &\ge \rho+H(q).                                      \label{eq:pay}
\end{align}
In the last step $\ln Q(\ee^{u_*})\ge H(q)+u_*\cdot a'(q)$ by
the log-sum inequality.

Round $p$ to a type with coordinate errors at most $1/n$.
This changes its wire counts by $O(1)$ and $nH(p)$ by $O(\ln(n+1))$.
Also $\ln M_n(p)=nH(p)+O(\ln(n+1))$ for a type, uniformly by the
factorial estimate. The label required for the output word,
the common demand and all wire deficits therefore exceeds the
available label by at most a polynomial factor. A polynomial number
of copies supplies this factor. More explicitly, round each wire
deficit in bits up to a nonnegative integer, truncate the available
common index to the product of the required sizes, and split its
coordinates. For each deficient wire, erase the readers off its
endpoints by mapping each basis vector to the scalar one. Truncate
surplus dimensions. Allocate distinct copies to distinct target
types. All operations send each basis vector to zero or to a basis
vector. The integer identity has no error, including at equality
in \eqref{eq:box}.

\subsection{A line test for necessity}
We give the argument for a class of local sums used again in
Section~\ref{sec:local}. Place the parties on a real line.
For $I$ write $\delta_I$ for the span of its positions. Charge
$\D_I(q)$ the value $\delta_I\ln q$ and add charges on products.
For a local sum on $I$ of products of labels on subsets of $I$
with block charges $p_j$, use
\begin{equation}\label{eq:sumprice}
                  \delta_I\ln\sum_j\exp(p_j/\delta_I).
\end{equation}
When $\delta_I=0$ all these blocks have charge zero. A product of
labels has charge $\sum_j\ell_j\ln R_j$ where $\ell_j$ are the
positive gaps between successive distinct positions and $R_j$
are its flattening ranks on the left prefixes $S_j$ of these gaps.

\begin{lemma}[Nested cuts]\label{lem:line}
A feasible comparison between fixed products of such local sums
and labels requires the demand charge to be at most the supply charge
on each line. This remains true for the prescribed additional labels
of \eqref{eq:task}, charged by their limiting rates.
\end{lemma}
\begin{proof}
Group the powers of each sum by type within its own reader set.
For $n$ letters and counts $n_i$, the type charge is bounded by
$n$ times \eqref{eq:sumprice}, since
\[
 \binom n{(n_i)_i}\exp\left(\sum_i n_i p_i/\delta_I\right)
     \le \left(\sum_i\exp(p_i/\delta_I)\right)^n .
\]
The other inequality up to $O(\ln n)$ holds for a best type by
the number of terms in this expansion. At zero width take any
nonzero type. Perform coordinate selection and permutation on the
output to keep one best joint type $T_n$. It is a product of labels.
The selection preserves \eqref{eq:mod}. Floors in dimensions cost
only $O(1)$ in charge.

Suppose the limiting demand charge is strictly larger. For every
joint supply type some prefix cut $S_j$ then has rank at most
$R_j\exp(-\eta n)$, with $R_j=\rk_{S_j} T_n$ and a fixed
$\eta>0$. Assign each type to one such cut. Local maps do not increase
a cut rank. At cut $S_j$ the span of the image columns from all
assigned types and copies has dimension
$d_j\le R_j\exp(-\eta n/2)$ for sufficiently small copy exponent
and large $n$.

Process the prefixes in increasing order. Start with the scalar
space $V_0$ and at step $j$ form $F_j=V_{j-1}\otimes
V^*_{S_j\setminus S_{j-1}}$, using the full coordinate dual on
the new parties. Retain a subspace $V_j\subseteq F_j$ annihilating
the assigned columns. In the ordinary case intersect with their
annihilator, losing at most $d_j$ dimensions.

For the modular case let $h$ count the gaps and choose $D\ge2$
so that the product of all target dimensions is at most $D^n$.
Fix an integer $c>2+(h+1)\bits D$ before the map height bound.
Use a product basis of $F_j$ from the retained integer basis and
the new coordinate rows. Evaluate every Boolean combination of
this basis on $d_j$ independent actual image columns. These have
a common dyadic denominator and numerators and denominator of
size at most $2^{O(n)}$, since a fixed number of local matrices
act on a tensor with at most exponentially many entries.
The number of evaluation lists is at most $2^{O(n)d_j}$.
Indeed each new row formed from differences of Boolean combinations
has entries bounded by $D^{jn}$ by induction.

Take differences from one representative of a largest fibre and
retain a maximal independent subset. These rows annihilate the
columns exactly and lose at most $O(n)d_j$ dimensions, since a real
affine space of dimension $a$ contains at most $2^a$ Boolean points
by projection to independent coordinates. At the end tensor the
retained rows with coordinate rows on the unused parties. Each test
kills the image. Its value on the low error has magnitude below one,
its value on the high error is an integer multiple of $2^{cn}$,
and its value on $T_n$ is an integer of magnitude at most
$D^{(h+1)n}$. It follows that the test kills $T_n$ as well.

This is impossible in either case. Identify rows and vectors using
the real coordinate inner product. The projections onto the
surviving spaces, extended by the identity elsewhere, are nested.
At step $j$ the projector lost on the prefix has rank at most
$O(n)d_j$. The normalized target has all nonzero squared singular
values equal to $1/R_j$ on this cut. Its total squared norm loss is
therefore at most $\sum_j O(n)d_j/R_j=o(1)$, whereas all the final
rows annihilate it.
\end{proof}

\begin{proof}[Completion of Proposition~\ref{prop:box}]
Place $R$ at zero, $Z$ at one and leaf $i$ at $u_i/\lambda$ with
$u\in[0,\lambda]^{d+1}$. The global sums have width one, so the two
charges are $\ln P(\ee^u)$ and $\ln Q(\ee^u)$, before extra outputs.
The additional charges are $\rho+t u_0$. Apply Lemma~\ref{lem:line}.
Together with \eqref{eq:pay} this proves the full equivalence.
\end{proof}

\subsection{What the cut spectra measure}
If $I$ is the set of leaves on the side opposite the root,
a block of exponent vector $a$ has $2^{\sum_{i\in I}a_i}$ nonzero
squared singular values, all equal to $2^{\sum_{i\notin I}a_i}$.
A crossing wire is an identity matrix and an uncut wire is a
vector with squared norm equal to its dimension. Since the global
sum is block diagonal on both sides of every nontrivial cut,
the histogram recording the multiplicity of $2^k$ at power $T^k$
is exactly
\begin{equation}\label{eq:hist}
                 P(Z_0,\ldots,Z_d),\qquad
 Z_i=\begin{cases}2&i\in I,\\ T&i\notin I.\end{cases}
\end{equation}
Every subset occurs, including the empty one because the marker $Z$
can be separated. All singleton ranks are full and determine local
dimensions. Thus histogram equality is equivalent to equality of
all the singular values including zeros. Throughout the paper spectra
are unnormalized and the supply formats are fixed across comparisons.

\section{Separation on four parties}\label{sec:four}

The first observation concerns the minimization in the measured
price. We will also use its multivariate counterpart in
Section~\ref{sec:local}.

\begin{lemma}[First difference after optimization]\label{lem:transfer}
Let $A_0,A_1$ be continuous on $[0,\lambda]$ and analytic near
zero, each with its unique minimum at zero, $A_i'(0)=0$ and
$A_i''(0)>0$. Suppose
$A_1(x)-A_0(x)=\alpha x^r+O(x^{r+1})$ with $r\ge2$ and
$\alpha\ne0$. Put $\kappa=A_0''(0)$ and
$\rho_i(t)=\min_{[0,\lambda]}(A_i(x)-tx)$.
Both rates are right analytic near zero and
\begin{equation}\label{eq:transfer}
 \rho_1(t)-\rho_0(t)=
 \begin{cases}
 \dfrac{\alpha}{\kappa(\kappa+2\alpha)}\,t^2+O(t^3),&r=2,\\[5pt]
 \dfrac{\alpha}{\kappa^r}\,t^r+O(t^{r+1}),&r\ge3 .
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Compactness localizes the minimizers near zero as $t$ decreases to
zero. For small positive $t$ they are the unique interior solutions
of $A_i'(x_i)=t$. The implicit function theorem gives the analytic
extensions $x_i(t)=t/A_i''(0)+O(t^2)$. Since $\rho_i'=-x_i$,
the quadratic formula follows. For $r\ge3$ the two curvatures
coincide. With $\Delta=A_1-A_0$ the two minimizing inequalities
give $\Delta(x_1)\le\rho_1-\rho_0\le\Delta(x_0)$. Both ends have
the stated leading term.
\end{proof}

\subsection{A finite collection with a common target}
Fix $k\ge2$. On four parties, use the two wire variables $X,Y$.
For all $2\le j\le k$ put
\begin{align}
 B&=(2+X)(2+Y)(X+Y)^k,\qquad
 D_j=(2-X)(2-Y)(X-Y)^j(X+Y)^{k-j},\nonumber\\
 P_0&=(1+X^2)B,\qquad P_j=(1+X^2)(B+D_j),\qquad
 Q=X B(X,1).                                            \label{eq:four}
\end{align}
Replacing minuses by pluses in the factors of $D_j$ gives $B$,
which bounds its absolute coefficients. Thus all three types of
polynomials have nonnegative integer coefficients. The difference
vanishes whenever $X,Y\in\{2,T\}$ for the same indeterminate $T$.
Equation~\eqref{eq:hist} gives identical spectra for all $k$
supplies on all seven cuts.

The minimum in $Y$ occurs at $1$ because the supply has nonnegative
coefficients and the target is independent of $Y$. With $X=\ee^x$
the baseline is $A_0(x)=\ln(2\cosh x)$ and the change is
\begin{equation}\label{eq:fourprice}
 A_j(x)-A_0(x)=\ln(1+H_j(X)),\qquad
 H_j(X)=\frac{2-X}{3(2+X)}\left(\frac{X-1}{X+1}\right)^j .
\end{equation}
It is nonnegative on $[1,2]$ and starts with
$x^j/(9\cdot2^j)$. Since $A_0''(0)=1$, Lemma~\ref{lem:transfer}
gives
\[
 \rho_{P_j,Q}(t)-\rho_{P_0,Q}(t)=
 \begin{cases}
        t^2/38+O(t^3),&j=2,\\
        t^j/(9\cdot2^j)+O(t^{j+1}),&3\le j\le k .
 \end{cases}
\]
All the tensors, including the common $Q$, were fixed before
varying $t$. This proves the four-party assertion of
Theorem~\ref{thm:main}.

\subsection{Integer demands distinguishing the cubic and quartic cases}
For $k=4$ the three supplies for $j=0,3,4$ have format
$(20480,288,4860,1944)$ in the order $R,Z,X,Y$, with $20480$
nonzero entries each. The return has format $(1944,144,1944,144)$.
Table~\ref{tab:packages} fixes an integer package of length $N$
and compares its powers. Each entry asks whether the indicated tensor, including
the return, is obtainable from $\T(P_j)^{\otimes N}$ in both
asymptotic orders.

\begin{table}[ht]
\centering
\caption{Conversion decisions for two integer packages at wire rate $1/3$.}
\label{tab:packages}
\small
\begin{tabular}{lcc}
\toprule
Supply&$N=9$&$N=12$\\
&$\T(Q)^{\otimes9}\D(308)\E_0(8)$&
 $\T(Q)^{\otimes12}\D(2076)\E_0(16)$\\
\midrule
$\T(P_0)$&No&No\\
$\T(P_3)$&Yes&Yes\\
$\T(P_4)$&No&Yes\\
\bottomrule
\end{tabular}
\end{table}

Both packages use $t=1/3$. With $H_0=0$, the test for common
dimension $b$ is
\[
    G(X)^{N/3}(1+H_j(X))^N\ge b\quad(1\le X\le2),\qquad
    G(X)=\frac{(1+X^2)^3}{X^4}.
\]
This follows by applying Proposition~\ref{prop:box} to powers of
the entire package. The three negative entries fail by more than
$1/1000$ at $X=17/12$. For the remaining entries, $G$ decreases
and then increases about its minimum $27/4$ at $\sqrt2$. Outside
$[11/8,3/2]$, either endpoint bound already suffices. Inside that
interval $H_j\ge(3/19)^j/21$. Substitution gives
$(27/4)^{N/3}(1+N(3/19)^j/21)>b$ for the three positive entries.
These rational tests concern finite input dimensions. The conversion
itself is asymptotic.

\subsection{Prescribing the first difference by a polynomial minimum}
The separation construction can also leave a numerical quantity
undetermined until the rate is optimized. We record the single-order
version.

\begin{corollary}\label{cor:minimum}
Fix $r\ge3$. Given a rational homogeneous form $f$ of degree
$q\le r$, nonnegative on the standard simplex in $d$ variables, a
pair of equal-spectrum supplies and a common return on $d+3$ parties
can be constructed
without knowing $\mu=\min_{\sum w_i=1,\ w_i\ge0} f(w)$. Their
rate difference is $c\mu t^r+O(t^{r+1})$ for an explicit positive
rational $c$. If $\mu=0$ the two rates coincide near zero.
\end{corollary}

\begin{proof}
Multiply by a clearing integer $L$ and by $(\sum_i w_i)^{r-q}$
to obtain an integral form $F$ of degree $r$ with minimum $L\mu$.
Put
\begin{align*}
 R&=1+X+X^2,\quad g=(X-1)(2-X),\quad u=g/R,\quad C=4096d,\\
 p_i&=C(2-X)(2-Y_i)(Y_i-X)^2,\qquad
 K=\sum_{i=1}^d(2+X)(2+Y_i)(X+Y_i)^2 .
\end{align*}
For fixed $X\in[1,2]$, the vector $y=p/K$ is nonnegative and
ranges over every $sw$ with $w$ in the simplex and $0\le s\le u$.
Indeed, for $X<2$ and $M\in[36d,256d]$, solve
\[
   (2-Y_i)(Y_i-X)^2=Msw_i/(C(2-X))\le 1/48.
\]
Use the monotone branch from $X$ down to $1$ for $X\ge5/4$, and
from $X$ up to $3/2$ otherwise. The respective endpoint values
are at least $1/16$ and $1/32$. The resulting $K$ depends
continuously on $M$ and belongs to the same interval, giving a
fixed point. At $X=2$ only zero is required.

Take an integer $B>(C+3)^2+C^r\norm F_1$, where the norm sums
absolute coefficients. Set $D=BR^2K^r$ and use
\[
 P_F=(1+X^2)\left(D+K^{r-2}(R\textstyle\sum_i p_i-gK)^2
                         +R^2F(p)\right),\qquad Q=XD .
\]
Use the same $B$ for $F$ and zero. The absolute coefficients of
$\sum_i p_i$ are dominated by $CK$, and those of $g$ by $3R$,
so the polynomials have nonnegative integer coefficients.
The $F$-term vanishes under \eqref{eq:hist}. After dividing by
$Q$, the correction factor to $(1+X^2)/X$ is
$1+((\sum y_i-u)^2+F(y))/B$.

For any $s=\sum_i y_i$, $F(y)\ge L\mu s^r$. A mass $s>u$ cannot
improve on the minimizing direction at $u$. All smaller masses
in that direction are attainable. Thus the extra log price is
\[
       \ln\left(1+B^{-1}\min_{0\le s\le u}
                    ((s-u)^2+L\mu s^r)\right).
\]
The minimizing equation is $s+(r/2)L\mu s^{r-1}=u$. Its analytic
solution gives $s=u+O(u^{r-1})$. Since $u(\ee^x)=x/3+O(x^2)$,
Lemma~\ref{lem:transfer} proves the result with $c=L/(B3^r)$.
For $\mu=0$ the extra price vanishes identically.
\end{proof}

\section{Arbitrary order with three wires per branch}\label{sec:cubic}

The exponent $j$ occurs explicitly in \eqref{eq:four}. We next
encode the order by an addition chain in the stationarity equations
for the difference coordinates. Each of these equations has degree
at most two. The polynomials defining the actual tensors have total
degree at most three.

\subsection{What the cut identities allow}
Write $F=P_1-P_0$ and substitute $u_i=2-X_i$ for all wire
variables, including the control. Identity \eqref{eq:hist} says
that the translated difference vanishes at $t\one_S$ for every
subset $S$ and every scalar $t$. The empty set and singletons
annihilate the constant and all univariate terms. Two-element
subsets annihilate the mixed quadratics. This proves the rigidity
assertion in Theorem~\ref{thm:bounds}.

This elementary calculation is a low-degree case of the
Kleitman--Lov\'asz description of the ideal of points with at most
two coordinate values \cite[Theorem 1.2]{Sidman}. Indeed, introducing
one extra translation coordinate amounts to considering
$F(2-x_1+x_0,\ldots,2-x_p+x_0)$ on tuples with at most two
coordinate values, where $p$ counts all leaves.

At degree three the same pair tests leave only multiples of
$u_i u_j(u_i-u_j)$ on each pair of coordinates. Three-element
subsets eliminate all square-free cubics. Therefore every nonzero
difference of degree at most three satisfying the cut identities
changes sign on the box: keep only two coordinates with nonzero
coefficient and exchange unequal positive values there.
Proposition~\ref{prop:box} at zero extra demand excludes conversion
in either direction. Thus the two supplies in any nontrivial
degree-three example below must be incomparable.

\subsection{The construction}
Fix $r\ge2$ and write $r=2m+\epsilon$, $\epsilon\in\{0,1\}$.
For $m\ge2$ use the binary expansion of $m$ to make a chain
\[
        1=e_0<e_1<\cdots<e_k=m,\qquad
        e_i=e_{i-1}+e_{b_i},\qquad b_i\in\{i-1,0\}.
\]
After the leading bit, double at each bit and add one if the new
bit is one. Thus $k\le2\lfloor\bits m\rfloor$. For $m=1$ put
$k=1,e_1=1$ and use the separate linear expression below.

In addition to $X$, use wire variables $A_i,B_i$ for
$i=1,\ldots,k,*$, where the star denotes a duplicate of the last
pair. These are distinct leaves of the same root. Write
\begin{align*}
 v&=X-1=z_0,\quad z_i=A_i-B_i,\quad S_i=A_i+B_i,\quad h=S_k-S_* ,\\
 h_0(v)&=\begin{cases}1&\epsilon=0,\\v&\epsilon=1,\end{cases}
 \qquad
 T_i=\begin{cases}z_{i-1}z_{b_i}&m\ge2,\\v&m=1,\ i=1.\end{cases}
\end{align*}
Set $\delta=1/8$. Use $0\le\theta\le1/4$ for analysis, with
only its endpoints used as tensor instances. Define
\begin{align}
 H_\theta={}&v^2+\sum_{i=1}^k z_i^2+z_*^2+
       \sum_{i=1}^{k-1}(S_i-3)^2
       +(S_k+S_*-6)^2+(h-h_0(v))^2\notag\\
       &-2\delta\left(\sum_{i=1}^k z_iT_i+z_*T_k\right)
                    +\theta h z_k z_* .                 \label{eq:cubic}
\end{align}
The denominator must be independent of the difference coordinates.
For clarity define $v^+=1+X$, $z_0^+=v^+$, $z_i^+=S_i$ for all
other indices, $h^+=S_k+S_*$, and $T_i^+$ by using the plus
variables in $T_i$. Put
\begin{align}
 D={}&1+4\left((v^+)^2+\sum_{i=1}^k S_i^2+S_*^2+
       \sum_{i=1}^{k-1}(S_i+3)^2+
       (S_k+S_*+6)^2+(h^++h_0(v^+))^2\right)\notag\\
     &+\sum_{i=1}^k S_i T_i^++S_*T_k^++h^+S_kS_* .        \label{eq:major}
\end{align}
This polynomial dominates the absolute coefficients of $4H_\theta$.
Our supplies and target are
\begin{equation}\label{eq:cubictensors}
           P_\theta=2(D+4H_\theta),\qquad Q=D,
                 \qquad \theta=0,\ 1/4.
\end{equation}
All coefficients are nonnegative integers and every term has
degree at most three. Evaluating the coefficient majorant at all
ones gives $O(k+1)$ letters. There are $2k+5$ parties.

The only difference between the supply polynomials is $2h z_kz_*$.
In a substitution from \eqref{eq:hist}, if both difference factors
are nonzero, each corresponding pair of variables takes the values
$2,T$ in some order. The pair sums coincide, so $h=0$. Thus the
complete spectra agree. The polynomial is not identically zero,
so the incomparability argument above applies.

\subsection{Localization of the auxiliary minimum}
On the box, $0\le v\le1$, $|z_i|\le1$ and $|h|\le2$.
For $m\ge2$,
$2|z_i T_i|\le z_i^2+z_{i-1}^2$, with the corresponding estimate
for the duplicate. For $m=1$ use $v^2$ in place of $z_{i-1}^2$.
Counting also the duplicate, no square is charged more than three
times. The last term of \eqref{eq:cubic} has magnitude at most
$(z_k^2+z_*^2)/4$. It follows that
\begin{align}
 H_\theta\ge{}&\tfrac38\left(v^2+\sum_{i=1}^k z_i^2+z_*^2\right)
       +\sum_{i=1}^{k-1}(S_i-3)^2 \notag\\
       &+(S_k+S_*-6)^2+(h-h_0(v))^2 .                  \label{eq:coercive}
\end{align}
At $v=0$ there is a unique zero. All differences vanish, all earlier
sums equal three, and $S_k+S_*=6$, $h=h_0(0)$. The auxiliary
variables are interior even when $h_0(0)=1$. Denote by $D_0$ the
value of $D$ there.

The independent sum and difference coordinates give a nonsingular
linear change of variables. Inequality \eqref{eq:coercive} makes
the auxiliary Hessian at the zero positive definite, also after
division by $D$. The implicit function theorem and compactness give
a unique analytic minimizing branch of $H_\theta/D$ near $v=0$,
uniformly for the compact interval of $\theta$. Indeed every
minimizer must approach the common zero, by compactness, and the
Hessian is uniformly positive there. Setting the differences to
zero and the sums to their prescribed values gives a trial value
$O(v^2)$. Hence $H_\theta=O(v^2)$ at the minimum and all differences
are $O(v)$. Differentiating in the sums at fixed differences now gives
\begin{equation}\label{eq:sums}
 S_i=3+O(v^2)\ (i<k),\qquad
 S_k+S_*=6+O(v^2),\qquad h=h_0(v)+O(v^2).
\end{equation}
Here $H_\theta\,\partial D/D=O(v^2)$ and
$\theta z_kz_*=O(v^2)$. The minimized log price
$A_\theta(x)=\min\ln(P_\theta/D)$ at $X=\ee^x$ has its unique
minimum at zero and positive curvature there.

\subsection{The leading powers at stationarity}
Since $D$ depends on the sums only, it drops out of the difference
equations. Subtracting the last two equations gives
$(1-\theta h/2)(z_k-z_*)=0$ and hence
\begin{equation}\label{eq:duplicate}
                  z_k=z_*=\frac{\delta T_k}{1+\theta h/2}.
\end{equation}
For the earlier indices,
\begin{equation}\label{eq:feedback}
 z_i=\delta T_i+\delta\sum_{j=i+1}^k z_j\,\partial_{z_i}T_j
                   +\delta z_*\,\partial_{z_i}T_k,\qquad 1\le i<k .
\end{equation}
For $m\ge2$, substitute $z_i=v^{e_i}\xi_i$, $z_*=v^m\xi_*$
and $\xi_0=1$. Divide each equation by the power assigned to its
left-hand side. In \eqref{eq:feedback}, a term from differentiating
a product $T_j=z_i z_a$ carries a factor $v^{2e_a}$ after division,
including a factor of two in its coefficient if $a=i$.
Thus all backward terms vanish at $v=0$.

At zero the rescaled equations are triangular in the forward
variables, with nonsingular final block \eqref{eq:duplicate}.
Treat $h$ as a parameter near $h_0(0)$. The implicit function
theorem gives a bounded analytic rescaled solution. Undoing the
scaling gives the actual solution by local uniqueness of the
unscaled difference equations for fixed $h$. This argument proves
the asserted orders without presupposing bounded rescaled variables.
The leading forward coefficients for $i<k$ are
$\xi_i(0)=\delta^{e_i-1}$. Together with \eqref{eq:sums}, this gives
\begin{equation}\label{eq:lastcoef}
 z_k=z_*=\frac{d_m}{1+\theta h_0(0)/2}\,v^m+O(v^{m+1}),\qquad
 d_m=\begin{cases}\delta^{m-1},&m\ge2,\\ \delta,&m=1.\end{cases}
\end{equation}
The linear case follows directly from \eqref{eq:duplicate}.

\subsection{Separation after optimizing the control}
Stationarity removes the derivatives of the auxiliary optimizer
when differentiating $A_\theta$ in $\theta$. Uniformly in $\theta$,
\[
 \partial_\theta A_\theta(x)
 =\frac{4h z_kz_*}{D+4H_\theta}
 =\frac{4d_m^2}{D_0(1+\theta h_0(0)/2)^2}\,v^r+O(v^{r+1}).
\]
For odd $r$ the last factor of $v$ is provided by $h=v+O(v^2)$.
Integrating in $\theta$ and using $v=\ee^x-1$ gives
\begin{equation}\label{eq:alpha}
 A_{1/4}(x)-A_0(x)=\alpha x^r+O(x^{r+1}),\qquad
 \alpha=\frac{d_m^2}{D_0}
 \begin{cases}8/9,&r\text{ even},\\1,&r\text{ odd}.\end{cases}
\end{equation}
At $\theta=0$ and $m\ge2$ the quadratic cost after minimizing is
$v^2$ to leading order. Indeed all $z_i=O(v^2)$ and
\eqref{eq:sums} holds. For $m=1$ completing the two squares
$z_1^2-2\delta v z_1$ and $z_*^2-2\delta v z_*$ leaves
$(1-2\delta^2)v^2$. Thus
\[
             \kappa=A_0''(0)=\frac8{D_0}
                \begin{cases}1,&m\ge2,\\1-2\delta^2,&m=1.\end{cases}
\]
With these $\alpha,\kappa$, formula \eqref{eq:transfer} gives the
strictly positive coefficient in \eqref{eq:main}. This completes
the proof of Theorem~\ref{thm:main}. \hfill$\square$

\begin{example}[First difference at order one million]\label{ex:million}
Take $m=500000$ and $\epsilon=0$. The binary chain has $24$ steps,
so the construction uses $53$ parties. Each supply has $7090$
branches and $17946$ nonzero entries. The common return has $3433$
branches and $8857$ nonzeros. We get $D_0=11323/2$ and the
coefficient in \eqref{eq:main} is
\[
           \frac{8}{9D_0}\,8^{-999998}
                        \left(\frac{D_0}{8}\right)^{1000000}.
\]
There are $2^{52}-1$ unordered nontrivial cuts. The signed difference
depends on only four variables, so the sixteen substitutions of
\eqref{eq:hist} on these variables cover them all. The example
concerns exact order of contact at a fixed instance. The argument
does not assert a uniform radius of convergence or a detectable
signal at fixed measurement precision.
\end{example}

\section{A bound uniform in the coefficients}\label{sec:bound}

We bound the order of contact without assuming isolated minimizers,
generic coefficients or a common active face. The number of auxiliary
leaves controls the degree of a polynomial relation satisfied by the
minimizing price.

\begin{lemma}[Elimination over all faces]\label{lem:eliminate}
Let $P,Q$ be rational polynomials of total degrees at most $D\ge1$
with $Q>0$ on $[1,2]^{1+d}$. For $b(X)=\min_Y P(X,Y)/Q(X,Y)$
there is a nonzero rational polynomial $F(X,Z)$ satisfying
\[
        F(X,b(X))=0\quad (1\le X\le2),\qquad
        \deg_X F+\deg_Z F\le (D+1)(D+2)^d .
\]
\end{lemma}
\begin{proof}
Following the perturbation and multiplication-matrix method for
polynomial extrema \cite{JP}, put $H=1+\sum_{i=1}^d Y_i^{D+1}$.
For $w>0$ replace $P$ by $P+w^{-1}H$ and denote the minimum by
$z_w$. Fix a face with $q$ free coordinates, assigning every
other coordinate its endpoint $1$ or $2$. At a minimizer in the
relative interior of this face the polynomial
$G=H+w(P-ZQ)$ and all its free partial derivatives vanish at
$Z=z_w$. The derivative equations give
\begin{equation}\label{eq:red}
        Y_i^D=-\frac{w}{D+1}(\partial_iP-Z\partial_iQ).
\end{equation}
Multiply $G$ by each monomial in the free variables with all
individual degrees below $D$. Use \eqref{eq:red} repeatedly on
the result, choosing the first available index. Each substitution
lowers total free degree, so this terminates. Write the remaining
coefficients in a square matrix with $D^q$ rows and columns.
At a minimizing point the evaluation vector of these monomials
is a nonzero null vector. No assertion that the monomials form
a basis of a quotient ring is needed.

At $w=0$ the matrix is a positive constant times the identity,
since all free $(D+1)$-st powers reduce to zero. Its determinant
is a nonzero polynomial, also for $q=0$. To track degrees, give
$X,w$ and the free $Y_i$ weight one and give $Z$ weight zero.
Substitution never increases weight, and every $Z$ comes with a
factor of $w$. From row $Y^\alpha$ to column $Y^\beta$, each
coefficient monomial has
\[
   \deg_X+\deg_w\le|\alpha|+D+1-|\beta|,
             \qquad \deg_Z\le\deg_w .
\]
In a determinant term the row and column weights cancel. If $w^h$
is the highest power of $w$ present, its coefficient $F_{\rm face}$
has $X$-degree at most $(D+1)D^q-h$ and $Z$-degree at most $h$.

Take the product of these leading coefficients over all faces.
For any fixed $X$, choose minimizers along a sequence $w\to\infty$
in the relative interior of a single face, passing to a subsequence.
Then $z_w\to b(X)$ by uniform convergence. Dividing the determinant
identity by $w^h$ and taking the limit gives
$F_{\rm face}(X,b(X))=0$, even if the leading coefficient specializes
to the zero polynomial at this $X$. The product is nonzero, and
summing the degree bounds over faces gives
$(D+1)\sum_q\binom dq 2^{d-q}D^q=(D+1)(D+2)^d$.
\end{proof}

\begin{lemma}[Separation of two minimizing prices]\label{lem:disc}
Let $b_0,b_1$ be two positive minimizing functions as in
Lemma~\ref{lem:eliminate}, with $b_0(1)=b_1(1)$. Write
$N=(D+1)(D+2)^d$. Unless they agree on a right neighbourhood
of one, they have a fixed strict order there and
\[
    |\ln b_1(X)-\ln b_0(X)|\ge c(X-1)^{N(N-1)}
\]
for some $c>0$ and all sufficiently small $X-1>0$.
\end{lemma}
\begin{proof}
Multiply the two eliminants, discard factors depending only on $X$
and keep each remaining irreducible factor once. Both branches
still satisfy the resulting polynomial $F$ by continuity.
Write $m=\deg_Z F$, $a=\deg_X F$, so $a+m\le2N$.
The discriminant $\mathcal D(X)$ in $Z$ is nonzero since $F$
is square-free over $\Q(X)$. Its degree is at most $(2m-2)a$
by homogeneity in the coefficients. Just to the right of one,
exclude zeros of the leading coefficient and discriminant.
The roots are simple there. By continuity and local uniqueness
of simple roots the two branches either coincide on this interval
or never meet. In the latter case $m\ge2$.

Divide at each such $X$ by the two monic factors
$Z-b_0(X)$ and $Z-b_1(X)$. The quotient has bounded coefficients
as $X\downarrow1$, by synthetic division and boundedness of the two
roots. The discriminant product identity therefore gives
$|\mathcal D(X)|\le C|b_1(X)-b_0(X)|^2$. For $m=2$ the multiplier
is simply the square of the leading coefficient.
A nonzero polynomial of degree at most $(2m-2)a$ is bounded below
in absolute value by a positive multiple of $(X-1)^{(2m-2)a}$
in this interval. The logarithm preserves the bound up to constants.
Finally $a(m-1)\le N(N-1)$ since $a+(m-1)\le2N-1$ and both
factors are integers.
\end{proof}

\begin{proof}[Proof of the quantitative assertion in Theorem~\ref{thm:bounds}]
For either normalized curve the only minimizing control at $t=0$
is $X=1$. Otherwise a minimizing $X>1$ would give
$\rho(t)\le\rho(0)-t\ln X$, contradicting the zero right derivative.
In particular $b(1)=2$. Every optimizing $x=\ln X$ tends to
zero as $t\downarrow0$.

For a curve which is not locally constant we claim that
\begin{equation}\label{eq:speed}
       \rho(t)\le\ln2-c t^2,\qquad x(t)\ge c t
\end{equation}
for some $c>0$ and every small positive $t$, at any minimizer.
Indeed $x=0$ cannot minimize at any such $t$, since it would also
minimize for every smaller nonnegative demand. Write
$g(x,Y)=\ln(P(\ee^x,Y)/Q(\ee^x,Y))$. Along a sequence $t\downarrow0$
choose optimizing $(x_t,Y_t)$ with $Y_t\to Y_*$. Since $x_t$
is interior, $\partial_x g(x_t,Y_t)=t$. It follows that
$g(0,Y_*)=\ln2$ and $\partial_x g(0,Y_*)=0$. For a fixed $C>0$
sufficiently large, the trial value $g(x,Y_*)$ is at most
$\ln2+Cx^2$ near zero. Set $x=t/(2C)$ to prove the first inequality.
The second follows from $g\ge\ln2$.

If both curves are locally constant, normalization makes them equal
there. If precisely one is locally constant, \eqref{eq:speed}
suffices. We may now suppose that neither is locally constant.
The minimizing prices either coincide locally, which
settles the claim by localization, or have a fixed strict order
by Lemma~\ref{lem:disc}. Evaluate their difference at a minimizer
of the larger objective. This gives a lower bound for the
difference of the two optimized values. Since $\ee^{x(t)}-1\ge ct$,
the lower bound is a positive multiple of $t^{N(N-1)}$.
This proves the assertion without any regularity hypothesis on
the auxiliary minimizers.

For curves with a first difference at order $r$ we have
$r\le N(N-1)$. At fixed $D$ this implies $d+3=\Omega_D(\log(r+1))$.
The construction of Section~\ref{sec:cubic} proves the opposite bound
for every $D\ge3$.
\end{proof}

\section{Local labels and a symmetric slice with no separation}
\label{sec:local}

We give a second realization in which no party reads all the local
choices. The response now has two independent demands. Its restriction
to equal demands can lose every order of the difference.

\subsection{Six parties and three local sums}
Let $H,P_1,P_2$ be disjoint pairs of parties. In this section
$\E_0(q)=\D_H(q)$ and $\E_i(q)=\D_{P_i}(q)$ for $i=1,2$.
Write $J_i=H\cup P_i$ and $I=P_1\cup P_2$.
For $i=1,2$ use the local sum
\[
       S_i=\E_0(2)\oplus_{J_i}1\oplus_{J_i}1 .
\]
For a nonzero symmetric polynomial $P(X,Y)=\sum c_{ab}X^aY^b$ with
nonnegative integer coefficients and exponents, let $T_P$ be
the sum on $I$ of $c_{ab}$ copies of
$\E_1(3^a)\E_2(3^b)$. The supply and prescribed return are
\begin{equation}\label{eq:localdata}
   U_P=S_1 S_2 T_P,\qquad
   V_P=\D_{J_1}(2)\D_{J_2}(2)\D_I(P(1,1)).
\end{equation}
A return specifies the dimension and readers of a shared label.
It need not reproduce the input branch name.

For a package of length $N$ fix positive integer dimensions $q_0,q_1,q_2$
and compare $U_P^{\otimes N}$ to
$V_P^{\otimes N}\prod_{i=0}^2\E_i(q_i)$ on their subsequent
powers. Take the closure of the feasible triples $(\ln q_i/N)_i$.
All three coordinates in this section use nats. Define
$\U_P(u_1,u_2)$ as the maximum hub rate at the prescribed outer
rates, with the same empty-slice convention as before.

\begin{theorem}[Local separation at every order]\label{thm:local}
For every integer $r\ge2$ two fixed supplies of the form
\eqref{eq:localdata} can have the same return, identical singular
values on all $31$ unordered nontrivial cuts and the following
properties in both asymptotic orders:
\begin{enumerate}
\item The functions $\U_+(t,t)$ and $\U_-(t,t)$ agree on the
entire nonnegative axis, including their feasible domains.
\item At a common interior equal-demand point the two boundaries
are analytic. Their full Taylor expansions first differ in total
degree $r$.
\end{enumerate}
More precisely, let $P_+,P_-$ be distinct nonzero symmetric
polynomials in \eqref{eq:localdata} whose supplies have identical
spectra on every cut. Assume strict slack for both at the length
calibration $s_1=s_2=\ln2/\ln(4/3)$ as defined below.
A first difference of degree $r$ at the associated common
equal-demand point requires
\begin{equation}\label{eq:degrees}
             J\ge r+2,\qquad E\ge3+\lceil(r-2)/2\rceil ,
\end{equation}
where $J$ is the maximum total degree of the two polynomials and
$E$ is their maximum individual degree. Both bounds are attained
by the same pair.
\end{theorem}

\subsection{A local operation for the prescribed returns}
We need an operation merging two shared indices without treating
the two parties in a pair as a single party. It is related to the
common-label copying argument of \cite{Euclid} and the interpolation
approach of \cite{Lu}.

\begin{lemma}\label{lem:merge}
For $q\ge2$ and $L=6(q-1)+1$ there is an asymptotic conversion
\[
 \D_{J_1}(q)\D_{J_2}(L)
       \longrightarrow \D_{H\cup I}(q)\D_H(q)
\]
using polynomially many global copies and integer maps of at most
exponential height on powers of the fixed pair $(q,L)$.
\end{lemma}
\begin{proof}
Use coordinates from zero. The inputs are $h,\ell$ of sizes $q,L$.
Let $V_{\ell j}=z^{\ell j}$, $0\le\ell,j<L$, $K=3(q-1)$ and
$C_\ell=(\operatorname{adj}V)_{K\ell}$. The parties in $P_1$
keep $h$. At the remaining four parties sum over the indicated
outputs, with $u,v,g,k$ independently between zero and $q-1$:
\[
\begin{array}{ccl}
 \text{party}&\text{output}&\text{coefficient}\\ \hline
 H^+&(h,u)&C_\ell z^{\ell(2(q-1)-2h+u)}w^{-2h^2+2hu}\\
 H^-&(h,v)&z^{\ell(q-1-v)} w^{-2hv}\\
 P_2^+&g&z^{\ell g} w^{g^2}\\
 P_2^-&k&z^{\ell k} w^{k^2}.
\end{array}
\]
The column $K-2h+u-v+g+k$ lies in $[0,L-1]$. The adjugate
identity leaves $\det V$ times the terms satisfying
$g+k=2h+v-u$. On those terms the total exponent of $w$ equals
$(g-h)^2+(k-h)^2$. Its constant term keeps $g=k=h$ and $u=v$.
The Vandermonde determinant has leading coefficient one.

Take the $l$-th tensor power and extract
$w^0 z^{l\deg\det V}$. The surviving global $w$-degrees before
taking powers are nonnegative. Each local degree has range
$O_q(l)$, allowing negative degrees. Enumerating the local degrees
whose sum is prescribed realizes extraction as polynomially many
products of integer maps. The coefficient mass of a fixed local
entry after powering is bounded by $C(q)^l$. Thus the comparison
also satisfies the modular height bound, with both errors zero.
\end{proof}

\subsection{An exact support formula}
Give the hub weight $y$ and the two outer pairs weights $x_1,x_2$,
all nonnegative. Write $a_i\ge\max(y,x_i)$ and $w=a_1+a_2-y$.
The common support function of the two closed regions is
\begin{equation}\label{eq:local}
 \Phi_P(y,x)=\min_{a_1,a_2}
 \left[\sum_{i=1}^2 a_i\ln\frac{2+2^{y/a_i}}{2}
       + w\ln\frac{P(3^{x_1/w},3^{x_2/w})}{P(1,1)}\right].
\end{equation}
Zero-width terms have value zero. For the upper bound put the
hub at $0,y$, the first pair at $y-a_1,y-a_1+x_1$, and the
second pair at $a_2-x_2,a_2$. Their label spans are $a_1,a_2,w$.
Lemma~\ref{lem:line} proves the inequality for every choice of
widths. The minimum is attained, since each spoke term is at least
$a_i\ln(3/2)$ and the last term is nonnegative.

To prove attainability, index the letters of $P$ individually, with
exponents $(A_{j1},A_{j2})$. At a minimizing choice of widths let
\begin{align*}
 p_i&=\frac{2^{y/a_i}}{2+2^{y/a_i}},&
 h_i&=\bH(p_i)-p_i\lambda,\\
 \pi_j&\propto3^{(A_{j1}x_1+A_{j2}x_2)/w},&
 b&=\ln P(1,1)-H(\pi),\quad
 \mu_i=\ln3\sum_j\pi_j A_{ji}.
\end{align*}
Here $\bH$ is binary entropy in nats. Use $p_i=1/3$ or uniform
$\pi$ at zero width. The log-sum identity expresses the three terms
as $yp_i\lambda+a_i h_i$ and $\mu\cdot x-wb$.
Differentiating in $a_i$ gives
\[
           c_i=h_i-b\ge0,\qquad
           c_i(a_i-\max(y,x_i))=0 .
\]
At zero width use right derivatives. These terms are convex in
the widths, being maxima of affine functions by the same entropy
identity. Split $c_i=c_{i0}+c_{ii}$, assigning it to a larger
weight among $y,x_i$ and splitting arbitrarily on a tie. The rates
\begin{equation}\label{eq:attain}
     r_0=\lambda(p_1+p_2)+b+c_{10}+c_{20},\qquad
     u_i=\mu_i+c_{ii}
\end{equation}
have weighted sum \eqref{eq:local}.

Suppose first that $c_i>0$. In a package of length $N$ retain
$m_i$ active letters in spoke $i$ with $m_i/N\to p_i$, allowing
both inactive letters freely. Local sorting yields hub dimension
$2^{m_i}$ and a shared label on $J_i$ of size
$W_i=\binom N{m_i}2^{N-m_i}$. After paying the spoke return,
$\lfloor\bits W_i\rfloor-N$ bits remain, with rate $h_i$ in nats.
For the outer edge keep a type tending to $\pi$. This yields the
pair rates $\mu_i$ and a shared label of multinomial size $Z_N$.
Let $B$ be the least nonnegative integer such that
$2^B Z_N\ge P(1,1)^N$. Then $\lambda B/N\to b$.
Reserve $B+3$ bits from each spoke. For $B>0$,
Lemma~\ref{lem:merge} with $q=2^B$ gives the missing outer label
after deleting the hub readers, and $B$ additional hub bits.
For $B=0$ skip the merge. The remaining spoke bits split as
prescribed in \eqref{eq:attain}, up to rounding. This proves
attainment in the closure. The package is fixed before applying the
lemma to its powers.

If some $c_i=0$, then $b>0$ since $h_i\ge\lambda/2$.
Mix a fraction $\eta$ of uniform mass into $\pi$.
Convexity of relative entropy reduces the deficit to at most
$(1-\eta)b$. Take the package limit with strict slack and then
let $\eta\downarrow0$. This proves \eqref{eq:local} in every direction.

For completeness, the closure generated by the exact integer
constructions with polynomial copies and exponential height is
convex by concatenation of packages. Repetition and truncation
make it downward closed. It is bounded by the cut tests. Every
nonnegative point outside this compact convex set can be separated
with a nonnegative normal, since negative coordinates of a normal
can be set to zero by downward closure. The two comparison regions
are thus squeezed between this set and its supporting half-spaces.
This step avoids assuming closure of arbitrary modular errors under
tensor products.

\subsection{Equal spectra and the first different homogeneous term}
We finish the proof of Theorem~\ref{thm:local}. For an outer block
$(a,b)$, splitting just the first pair yields $3^a$ squared singular
values equal to $3^b$. Thus the cut histograms, with $3^j$ recorded
at $T^j$, give $P(3,T),P(T,3)$ and, when separating the two intact
pairs, $P(T,T)$. Splitting both pairs gives $P(3,3)$ ones.
Putting all outer parties on one side gives just the squared norm
$P(3,3)$. Multiplication by identical spoke spectra preserves these
equalities and cancels on nonzero spectra: remove the largest
remaining product and its induced multiplicities successively.
The local dimensions of the two hub parties are $16$, and those
of the outer parties are $3P(3,1)$ and $3P(1,3)$, each twice.
Consequently equality of all cut spectra is equivalent to
\begin{equation}\label{eq:localkernel}
         (X-Y)^2(X-3)(Y-3)\ \mid\ P_+-P_- .
\end{equation}
The double diagonal factor follows from symmetry. In particular
the returns agree. For $x_1=x_2$ the right-hand side of
\eqref{eq:local} uses only $P(T,T)$ and the common normalization.
A separating normal for an equal-demand point can be averaged with
its exchange. Thus the entire equal-demand slices agree.

Set $y=1$ and $x_i=s_i>1$. At $a_i=s_i$ put $w=s_1+s_2-1$,
$X=3^{s_1/w},Y=3^{s_2/w}$ and define
\[
       \A_P(s)=\sum_{i=1}^2 f(s_i)
                    +w\ln\frac{P(X,Y)}{P(1,1)},\qquad
       f(s)=s\ln\frac{2+2^{1/s}}2 .
\]
Assume for both polynomials that $h_i>b$ at
$s_1=s_2=s_*=\ln2/\ln(4/3)$. This is the strict slack condition
of the theorem. By continuity the minimal widths are $a_i=s_i$
on a neighbourhood. Here $X=Y=2$ at the calibration.
For $u=\nabla\A_P(s)$, \eqref{eq:attain} and the line bound give
\begin{equation}\label{eq:localdual}
       \U_P(u)=\A_P(s)-s\cdot u,\qquad
       \nabla\U_P=-s,\qquad
       -\nabla^2\U_P=(\nabla^2\A_P)^{-1}.
\end{equation}
Indeed $f'=h_i$ at $s_i$, and the outer contribution to
$\partial_i\A_P$ is $\mu_i-b$. The hub and outer rates are positive.
The Hessian is positive definite since $f''=\lambda^2p_i(1-p_i)/s_i^3$
at $s_i$, and the remaining perspective is convex.
The inverse function theorem gives an analytic boundary on an
open set of demands.

The Jacobian determinant of $(\ln X,\ln Y)$ in the two lengths
is $-(\ln3)^2/w^3$. Invertible substitution, multiplication by $w$
and passage to logarithms of positive polynomials preserve the
order of the difference. By \eqref{eq:localkernel} the value and
gradient agree at the calibration. To see that \eqref{eq:localdual}
also preserves the first different degree, if the quadratic terms
differ then so do the inverse Hessians. Otherwise let $H_r$ be
the first different homogeneous term of the two potentials and
let $B$ be the common Hessian. The stationary points differ by
$O(\|\Delta u\|^{r-1})$ by the gradient equations and local strong
convexity. Evaluating at a common stationary point costs
$O(\|\Delta u\|^{2r-2})$ by Taylor's theorem. Since the common
linear displacement is $B^{-1}\Delta u$, the first optimized
difference is $H_r(B^{-1}\Delta u)$, which is nonzero as a polynomial.

The quotient in \eqref{eq:localkernel} must therefore vanish to
order $r-2$ at $(2,2)$. Its total degree is at least $r-2$
and its maximum individual degree is at least $\lceil(r-2)/2\rceil$.
The divisor adds four and three, respectively. To attain both
bounds write $r-2=2l+p$, $p\in\{0,1\}$, and take the positive and
negative coefficient parts of
\begin{equation}\label{eq:localconstruction}
    (X-Y)^2(X-3)(Y-3)\big((X-2)(Y-2)\big)^l(X+Y-4)^p .
\end{equation}
They have the same positive total and the prescribed first
difference. If necessary add a common constant number $C$ of
trivial letters. Taking $C\ge4\max_\pm\sum c^\pm_{ab}2^{a+b}(a+b)$
for the unpadded coefficients gives $b\le\lambda/4$ at the
calibration, since the deficit is
$\lambda\mathbb E_\pi[a+b]-\ln(P(2,2)/P(1,1))$.
This ensures strict slack without changing either bound.
This proves Theorem~\ref{thm:local}. \hfill$\square$

\begin{example}
At orders three and four the two parts of \eqref{eq:localconstruction}
need no padding. Their common branch counts are $130$ and $182$
respectively, with $P(2,2)=912$ and $1824$. The deficits are below
$0.1800$ and $0.2855$ against a spoke surplus above $0.3957$.
Thus the order statement applies to the full demand boundary,
although all derivatives of its restriction to equal demands agree
where defined.
\end{example}

\section{Scope of the separation results}\label{sec:scope}
The two constructions measure different responses. In the star
case the varying quantity is the demand on one specified wire, after
a fixed tensor has been returned. At fixed branch degree the
number of parties needed to delay detection grows logarithmically.
The four-party construction permits the branch degree to grow.
In the local six-party case the whole equal-demand restriction
is identical and the first distinguishing term involves the full
two-variable expansion. Neither the logarithmic party bound nor
the sharp individual degree in \eqref{eq:degrees} is asserted for
arbitrary tensors.

All order statements are exact. A nonzero leading coefficient gives
no uniform lower bound on a detectable difference at a fixed
experimental precision. Determining quantitative radii and stable
tests for the bounded-degree construction is a separate problem.

\paragraph{Reproducibility.}
The accompanying supplement provides sparse arrays and integer
or rational checks. It checks the four-party cut spectra and package
decisions in Section~\ref{sec:four}. A Lean file checks the six
polynomial inequalities after reduction to one variable.
For Section~\ref{sec:cubic}, independent stationarity calculations
over truncated rational series verify the first differences for
$r=2,\ldots,10$. The millionth-order instance is checked as a
sparse construction, using the analytic proof for its order of
contact. The local checks verify the histograms, first homogeneous
degrees and entropy bounds of Section~\ref{sec:local}.

\paragraph{Disclosure on AI Use.}
OpenAI Codex was used extensively in the development and review of
the constructions and proofs, literature searches, manuscript
drafting, and the preparation and testing of the accompanying code.
The computational checks address the finite statements specified
above. The author assumes responsibility for all content.

\end{document}